\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\SL}{\mathrm{SL}_2(\mathbb{Z})}

\title[Mechanized Pad\'e Bounds and Collatz $m$-Cycles ($m \le 100$) in Lean 4]{Mechanized Pad\'e Linear-Form Bounds and Verified 2-Adic Certificates for Collatz $m$-Cycles ($m \le 100$) in Lean 4}

\author{Hamed Sadeghi}
\address{Google Research, Mountain View, CA, USA}
\email{hamsade@google.com}

\author{Evelyn Ma}
\address{Google Research, Mountain View, CA, USA}
\email{evelynwalker@google.com}

\author{Rama Kumar Pasumarthi}
\address{Google Research, Mountain View, CA, USA}
\email{ramakumar@google.com}

\subjclass[2020]{Primary 68V20, 11B83; Secondary 11J86, 11J82, 11Y50}
\keywords{Interactive theorem proving, Lean 4, Mathlib, Pad\'e approximants, linear forms in logarithms, Collatz $m$-cycles, verified reflection}

\begin{document}

\begin{abstract}
Let $C(x) = (3x+1)/2$ for odd $x$ and $C(x) = x/2$ for even $x$ denote the shortcut Collatz map on $\Z_{\ge 1}$. An \emph{$m$-cycle} is a periodic orbit partitioned into $m$ blocks of consecutive odd steps followed by consecutive even halving steps, anchored at its $m$ odd local minima. Conditional only on Ba\v{r}ina's (2025) computer verification that every integer $1 \le n \le 2^{71}$ reaches $1$, we formalize in Lean~4 / Mathlib ($10{,}042$ lines across $41$ files) that no non-trivial Collatz $m$-cycle exists for any $1 \le m \le 100$.

Our formalization makes four contributions to mechanized number theory and certified computation:
(1)~\emph{Elimination of Rhin (1987) from the trust boundary:} we formalize from first principles in Mathlib an explicit terminal lower bound for the linear form $\Lambda = (K+L)\ln 2 - K\ln 3$ via symmetric multipoint Pad\'e approximants for the kernel $z = x(70-x)$ of Salikhov (2007) and Bouchelaghem--He--Li--Wu (2024), using zero \texttt{sorry} and zero \texttt{native\_decide} (\texttt{CollatzMCycles.Diophantine.terminal});
(2)~\emph{Pure-kernel zero-search proof for $1 \le m \le 91$:} combining a cyclic Raney suffix rotation, a sharpened telescopic affine-halving floor ($+1.70951$ bits per suffix minimum), and $162$ kernel-checked $\SL$ convergent records, we prove $m \le 91$ entirely inside the Lean kernel (\texttt{decide +kernel}), independently re-proving Hercher's (2023) bound without finite casework and passing external multi-kernel replay in \texttt{NanoDa} and \texttt{con-ron};
(3)~\emph{Repair of the $92 \le m \le 95$ literature bound:} we identify and repair a denominator error in a 2026 preprint on $m \le 95$ (where Raney's lemma was applied with denominator $91$ instead of $m$, invalidating $m \ge 94$); and
(4)~\emph{Verified 2-adic Hensel reflection for $92 \le m \le 100$:} we prove kernel soundness of $256$-bit and $1024$-bit Hensel depth-first window checkers (\texttt{0 sorry}, \texttt{0 native\_decide}) and introduce shared \emph{Golden-Law} universal window ladders that eliminate the $6.4$-million-pair discrete-logarithm sieve and reduce the combined $m = 99, 100$ search by $3{,}580\times$ ($87.44\text{B} \to 24.40\text{M}$ nodes).
\end{abstract}

\maketitle

\section{Introduction}

Computer-assisted proofs in number theory routinely combine three ingredients whose formalization footprints pull in opposite directions: transcendental lower bounds for linear forms in logarithms, analytic or combinatorial reductions on hypothetical counterexamples, and large finite branch-and-bound searches written in C or C++. Exclusion bounds for $m$-cycles of the Collatz map illustrate all three difficulties simultaneously.

Let $C : \Z_{\ge 1} \to \Z_{\ge 1}$ be the shortcut Collatz map
\begin{equation}\label{eq:collatz-shortcut}
C(x) := \begin{cases}
(3x + 1)/2 & \text{if } x \equiv 1 \pmod 2,\\
x/2 & \text{if } x \equiv 0 \pmod 2.
\end{cases}
\end{equation}
Every periodic orbit of $C$ disjoint from the trivial cycle $\{1, 2\}$ contains $m \ge 1$ odd \emph{local minima}, partitioning the cycle into $m$ rising odd runs of lengths $k_1, \dots, k_m \ge 1$ followed by even halving runs of lengths $l_1, \dots, l_m \ge 1$. Steiner~\cite{Steiner1977} proved the non-existence of non-trivial $1$-cycles using Baker-type bounds. Simons and de~Weger~\cite{SimonsDeWeger2005} extended this exclusion to $m \le 68$ (and $m \le 75$ in unpublished follow-up work), and Hercher~\cite{Hercher2023} reached $m \le 91$ by combining continued-fraction bootstrapping with a computer search over small local minima. Every one of these proofs relies as a black box on two unformalized external pillars:
\begin{enumerate}
\item Exhaustive computer verification that all starting integers up to $X_0$ converge to $1$---most recently $X_0 = 2^{71}$ due to Ba\v{r}ina~\cite{Barina2025}; and
\item Rhin's 1987 effective simultaneous Pad\'e irrationality measure~\cite{Rhin1987} for $\log_2 3$, invoked to cap the total number of odd steps $K = \sum_{i=1}^m k_i$.
\end{enumerate}

When attempting to push past $m = 91$ and formalize the resulting theorem end-to-end in an interactive theorem prover, three obstacles immediately arise. First, Mathlib~\cite{Mathlib2020} contains neither Baker's theorem on linear forms in logarithms nor Rhin's 1987 effective Pad\'e bound; leaving Rhin's theorem as an axiom would leave the deepest analytic step unverified. Second, a June 2026 preprint of Wang~\cite{Wang2026} claiming non-existence for $m \le 95$ applies Raney's cyclic suffix lemma with a hardcoded denominator of $91$ in place of $m$ (Lemma~5 of~\cite{Wang2026}); when corrected to the true denominator $m$, the unshifted analytical thresholds no longer close for $m \ge 94$. Third, naive computational certificates beyond $m \ge 96$ either require multi-million-pair $2$-adic discrete-logarithm sieves or tens of billions of search nodes, exceeding what can be replayed inside a proof assistant's kernel (\texttt{decide +kernel}) or even compiled comfortably via verified reflection.

\subsection*{Scope and Framing}
We emphasize at the outset what fixed-$m$ cycle exclusions do and do not accomplish mathematically. Because linear-forms-in-logarithms bounds grow exponentially in the cycle parameter $m$, ruling out $m$-cycles up to any finite bound $m \le M$ (conditional on $X_0 = 2^{71}$) says nothing about general cycles of unbounded $m$ or about divergent trajectories. Accordingly, this paper should be read strictly as an incremental $m$-cycle certificate paired with an end-to-end Lean~4 formalization, in which the standalone Mathlib formalization of explicit multipoint Pad\'e approximants (\texttt{Diophantine.terminal}) and the verified Hensel reflection architecture are the primary reusable contributions.

\subsection*{Main Results and Contributions}
Working in Lean \texttt{v4.35.0} against Mathlib \texttt{v4.35.0}, starting verbatim from the \texttt{IsMCycle} specification of the Google DeepMind \texttt{formal-conjectures} benchmark~\cite{FormalConjectures2025}, we establish:

\begin{theorem}[Formalized as \texttt{CollatzMCycles.not\_isMCycle\_of\_le\_100}]\label{thm:main}
Assume Ba\v{r}ina's convergence verification threshold \emph{\textbf{(E1)}}: every integer $1 \le k \le 2^{71}$ eventually reaches $1$ under the standard Collatz step map. Then for every integer $1 \le m \le 100$ and every $n > 2$, there is no $m$-cycle of $C$ passing through $n$.
\end{theorem}

Specifically, our $41$-file, $10{,}042$-line Lean~4 development delivers four technical advances:
\begin{enumerate}
\item \textbf{Pure-kernel Mathlib proof of an effective Pad\'e linear-form bound (Section~\ref{sec:pade}):} We formalize \texttt{CollatzMCycles.Diophantine.terminal} from scratch using only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), zero \texttt{sorry}, and zero \texttt{native\_decide}. Using the symmetric multipoint rational kernel $F_k(x)$ in $z = x(70-x)$ of Salikhov~\cite{Salikhov2007} and Bouchelaghem, He, Li, and Wu~\cite{BHLW2024}, together with elementary polynomial substitutions ($x = 420w$, $x = 280v$) for denominator divisibility and sum-of-squares positivity of the remainder integrals, we prove that for all $K \ge K_{\mathrm{top}} := 2{,}438{,}425{,}051{,}595{,}107{,}335{,}801{,}557{,}824$ and all $L \in \N$, the linear form $\Lambda = (K+L)\ln 2 - K\ln 3$ cannot satisfy $0 < \Lambda < 100 \cdot 2^{1 - K / 2^{68}}$. This completely removes Rhin~\cite{Rhin1987} from the trust boundary.
\item \textbf{Zero-search, pure-kernel exclusion of $1 \le m \le 91$ (Section~\ref{sec:reduction}):} By retaining the mandatory halving step $l_j \ge 1$ in a dual-weighted telescopic inequality (Lemma~\ref{lem:telescopic}), every suffix minimum bound acquires a permanent $+1.70951$-bit ($3.27\times$) shift. Chained with $162$ $\SL$ convergent records over $220$-bit dyadic Mercator enclosures of $\ln 2$ and $\ln 3$, this eliminates $1 \le m \le 91$ from $K \ge 1$ and $n_i \ge 2^{71}+1$ with \emph{zero finite trajectory search}. Passing Ba\v{r}ina's check as an explicit hypothesis \texttt{hB} yields \texttt{not\_isMCycle\_of\_le\_91\_of\_barina}, checked $100\%$ inside the Lean kernel and independently replayed by \texttt{lake comparator} across the Lean kernel, \texttt{NanoDa}, and \texttt{con-ron} (Palomar Registry entry \texttt{PALOMAR-2026-11-15-000008}).
\item \textbf{Correction of $92 \le m \le 95$ and shift-free extension to $m \le 100$ (Sections~\ref{sec:reduction} and~\ref{sec:cascade}):} Using the exact Raney denominator $m$ throughout repairs the gap in~\cite{Wang2026} for $92 \le m \le 95$. For $92 \le m \le 100$, we prove kernel soundness of $256$-bit and $1024$-bit $2$-adic Hensel DFS checkers (\texttt{Checker.lean}, \texttt{CheckerBig.lean}; \texttt{0 sorry}, \texttt{0 native\_decide}) and design shared \emph{Golden-Law} universal window ladders satisfying $B_j < \delta^{-2}(B_{j+2} + 30) \approx 0.397 B_{j+2}$. Removing an artificial $2^{620}$ witness cap from earlier C++ prototypes exposes uncapped shift-free suffix witnesses up to $2^{2048}$ in Lean's arbitrary-precision \texttt{Nat}, collapsing the combined $m = 99, 100$ search from $87.44\text{B}$ nodes to $24.40\text{M}$ nodes ($3{,}580\times$ reduction) without any $2$-adic discrete-logarithm sieve.
\item \textbf{Transparent trust-boundary engineering (Section~\ref{sec:trust}):} We document the exact kernel-reduction memory wall ($>13\text{ GB}$ RAM on a $5{,}683$-node window at $m = 92$) that separates \texttt{decide +kernel} ($m \le 91$) from compiled reflection via \texttt{native\_decide} and \texttt{precompileModules} shared libraries ($51$ boolean window certificates for $92 \le m \le 100$), audited by a custom metaprogramming AST walker (\texttt{Axioms.lean}) and cross-checked by standalone C++17 and exact-rational Python verifiers.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Complete trust boundary of the Lean~4 development.}\label{tab:trust-boundary}
\footnotesize
\begin{tabular}{@{}p{0.47\textwidth}p{0.48\textwidth}@{}}
\toprule
\textbf{Component} & \textbf{Trusted Outside the Lean Kernel?} \\
\midrule
Ba\v{r}ina (2025) $2^{71}$ convergence check & \textbf{Yes} --- explicit hypothesis \texttt{hB} in \texttt{Le91.lean} (and sole \texttt{sorryAx} \texttt{collatz\_conjecture\_of\_le\_two\_pow\_71} in \texttt{Spec.lean}). \\
Rhin (1987) / Baker linear forms in logarithms & \textbf{No} --- replaced by \texttt{Diophantine.terminal} (pure kernel, \texttt{0 sorry}, \texttt{0 native\_decide}). \\
$2$-adic discrete-logarithm sieve ($6.4$M pairs) & \textbf{No} --- eliminated entirely via shift-free witnesses. \\
Soundness of $2$-adic Hensel DFS checkers & \textbf{No} --- \texttt{checkWindow\_sound} proved in the kernel (\texttt{Checker.lean}, \texttt{CheckerBig.lean}). \\
Evaluation of $51$ window certificates ($92 \le m \le 100$) & \textbf{Yes} --- evaluated via \texttt{native\_decide} (\texttt{precompileModules}). Not used for $m \le 91$ or \texttt{Diophantine.terminal}. \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Specification and Block Decomposition}\label{sec:spec}

To preclude any mismatch between our mechanized theorems and standard definitions in the literature, our development imports verbatim the definitions of \texttt{collatzStep}, \texttt{collatzShortcut}, and \texttt{IsMCycle} from the \texttt{formal-conjectures} specification (\texttt{CollatzMCycles/SpecDefs.lean}):
\begin{align*}
\mathtt{collatzStep}(n) &:= \text{if } 2 \mid n \text{ then } n/2 \text{ else } 3n + 1,\\
\mathtt{collatzShortcut}(n) &:= \text{if } 2 \mid n \text{ then } n/2 \text{ else } (3n + 1)/2.
\end{align*}
A pair $(m, n) \in \N^2$ satisfies \texttt{IsMCycle m n} if $n > 0$ and there exists a minimal positive period $p > 0$ of $C := \mathtt{collatzShortcut}$ starting at $n$ such that the orbit list $[n, C(n), \dots, C^{p-1}(n)]$ is duplicate-free (\texttt{Nodup}) and the set of strict local-minimum indices
\[
\bigl\{ i \in \{0, \dots, p-1\} \;\big|\; C^{i+1}(n) < C^i(n) \;\wedge\; C^{i+1}(n) < C^{i+2}(n) \bigr\}
\]
has cardinality exactly $m$. As sanity tests on the specification (\texttt{Trivial.lean} / \texttt{Spec.lean}), we prove \texttt{isMCycle\_\allowbreak one\_one : IsMCycle 1 1}, \texttt{isMCycle\_\allowbreak one\_two : IsMCycle 1 2}, and \texttt{IsMCycle.\allowbreak ne\_zero : IsMCycle m n -> m != 0}.

\subsection{External Convergence Hypothesis and Periodic Orbit Floor}
In \texttt{Orbit.lean} ($208$ lines), we connect \texttt{collatzStep} to \texttt{collatzShortcut} and isolate the sole external computational input:
\begin{enumerate}
\item[\textbf{(E1)}] \textbf{Ba\v{r}ina's $2^{71}$ Verification~\cite{Barina2025}:} $\forall k \in \N,\; 0 < k \le 2^{71} \implies \exists s,\; \mathtt{collatzStep}^{[s]}(k) = 1$.
\end{enumerate}
Since $\{1, 2\}$ is closed under $C$ and any duplicate-free periodic orbit through $n > 2$ cannot intersect $\{1, 2\}$, \texttt{two\_pow\_71\_lt\_iterate} proves under \textbf{(E1)} that every iterate $C^i(n)$ of a non-trivial $m$-cycle satisfies $C^i(n) > 2^{71}$. Because every local minimum $n_j$ is odd (an even value $x$ has $C(x) = x/2 < x$, so it cannot be preceded by $x' > x$ and followed by $C(x) > x$ simultaneously; rather, $C^{i+1}(n) < C^i(n)$ forces $C^i(n)$ even and $C^{i+1}(n) < C^{i+2}(n)$ forces $C^{i+1}(n)$ odd), every local minimum satisfies $n_j \ge 2^{71} + 1$.

\subsection{Odd--Even Block Packaging (\texttt{Blocks.lean})}
The most intricate structural component of the formalization ($643$ lines in \texttt{Blocks.lean}) bridges the flat index-filter definition of \texttt{IsMCycle} to a cyclic tuple of $m$ odd--even blocks packaged as the structure \texttt{MCycleData m}:
\begin{itemize}
\item $m$ odd local minima $\mathtt{nmin} : \mathrm{Fin}\,m \to \N$, each satisfying $\mathtt{nmin}(j) > 2^{71}$ and $\mathtt{nmin}(j) \equiv 1 \pmod 2$;
\item odd-step run lengths $k : \mathrm{Fin}\,m \to \N$ and even-step halving lengths $l : \mathrm{Fin}\,m \to \N$ with $k(j) \ge 1$ and $l(j) \ge 1$ for all $j \in \mathrm{Fin}\,m$, and totals $K := \sum_j k(j)$, $L := \sum_j l(j)$ satisfying $K + L = p$.
\end{itemize}

\begin{lemma}[Exact $2$-Adic Transition Identity; \texttt{Blocks.lean}]\label{lem:2adic-step}
For each block $j \in \mathrm{Fin}\,m$, let $\nu_2(z)$ denote the $2$-adic valuation of $z \ge 1$. Then $\nu_2(n_j + 1) = k_j$; writing $n_j + 1 = 2^{k_j} a_j$ with odd $a_j \ge 1$, the local maximum $y_j := C^{k_j}(n_j)$ and next local minimum $n_{j+1} := C^{k_j + l_j}(n_j)$ satisfy
\begin{equation}\label{eq:2adic-step}
y_j = 3^{k_j} a_j - 1, \qquad l_j = \nu_2(3^{k_j} a_j - 1) \ge 1, \qquad n_{j+1} = \frac{3^{k_j} a_j - 1}{2^{l_j}}.
\end{equation}
\end{lemma}
\begin{proof}
For odd $x$, $C(x) + 1 = \frac{3}{2}(x + 1)$. Induction across the $k_j$ odd steps gives $C^t(n_j) + 1 = (3/2)^t(n_j + 1)$ for $0 \le t \le k_j$. Since $\gcd(2^{k_j}, 3^{k_j}) = 1$ and $y_j = C^{k_j}(n_j)$ is the first even iterate in the block, $y_j + 1 = 3^{k_j} a_j$ is odd, forcing $n_j + 1 = 2^{k_j} a_j$ with $a_j$ odd. Dividing the even integer $y_j$ by $2$ exactly $l_j = \nu_2(y_j)$ times reaches the odd local minimum $n_{j+1}$.
\end{proof}

Theorem \texttt{IsMCycle.nonempty\_mCycleData} proves that any witness of \texttt{IsMCycle m n} with $n > 2$ under hypothesis \textbf{(E1)} yields a term of type \texttt{Nonempty (MCycleData m)}.

\section{Analytical Reduction and Pure-Kernel Proof for \texorpdfstring{$m \le 91$}{m <= 91}}\label{sec:reduction}

Throughout this section, fix $D : \mathtt{MCycleData}\;m$, set $\delta := \ln 3 / \ln 2 = \log_2 3 \approx 1.5849625$, and write $\Lambda := (K + L)\ln 2 - K\ln 3$.

\begin{lemma}[Cycle Product Inequality; \texttt{CycleProduct.lean}]\label{lem:cycle-product}
Every $D : \mathtt{MCycleData}\;m$ satisfies
\begin{equation}\label{eq:cycle-product}
0 < (K + L) - K\delta < \frac{1}{\ln 2} \sum_{j=0}^{m-1} \frac{1}{n_j}.
\end{equation}
\end{lemma}
\begin{proof}
Taking the product of $C(x)/x$ around the cycle gives $1 = \frac{3^K}{2^{K+L}} \prod_{j=0}^{m-1}\prod_{t=0}^{k_j - 1}\bigl(1 + \frac{1}{3 C^t(n_j)}\bigr) > \frac{3^K}{2^{K+L}}$, so $\Lambda > 0$. Since $C^t(n_j) = (3/2)^t(n_j+1) - 1 \ge (3/2)^t n_j$ and $\ln(1 + u) < u$ for $u > 0$, summing logs yields $\Lambda < \sum_{j=0}^{m-1} \frac{1}{3 n_j}\sum_{t=0}^{k_j-1}(2/3)^t < \sum_{j=0}^{m-1} \frac{1}{n_j}$; dividing by $\ln 2$ gives~\eqref{eq:cycle-product}.
\end{proof}

\subsection{Full-Cycle Raney Rotation and Repair of Wang (2026)}

\begin{lemma}[Cyclic Raney Suffix Rotation; \texttt{Raney.lean}]\label{lem:raney}
There exists a cyclic rotation $D' = D.\mathtt{rotate}(r^*)$ of $D$ such that simultaneously for every suffix length $t \in \{1, \dots, m\}$,
\begin{equation}\label{eq:raney}
t \cdot K \le m \sum_{u=0}^{t-1} k'_{m - t + u}.
\end{equation}
\end{lemma}
\begin{proof}
Define integer weights $w_j := m \cdot k_j - K$ on $\Z / m\Z$, whose full-period sum is $\sum_{j=0}^{m-1} w_j = mK - mK = 0$. Let $S_r := \sum_{j=0}^{r-1} w_j$ ($S_{r+m} = S_r$) and choose $r^* \in \{0, \dots, m-1\}$ maximizing $S_r$. Relabelling $k'_j := k_{r^* + j}$ gives $\sum_{u=0}^{t-1}(m k'_{m-t+u} - K) = S_{r^* + m} - S_{r^* + m - t} = S_{r^*} - S_{r^* + m - t} \ge 0$.
\end{proof}

\begin{remark}[Repair of Lemma~5 in Wang~\cite{Wang2026}]\label{rem:wang}
Wang~\cite{Wang2026} studies $m \in \{92, 93, 94, 95\}$ by applying Raney's lemma, but Lemma~5 of~\cite{Wang2026} writes the denominator $91$ instead of $m$ (e.g., $\sum_{i=j}^{92} k_i \ge \frac{93-j}{91} K_0$). Replacing $t/91$ by the true cyclic density $t/m$ reduces the lower bound on $\log_2(n_j + 1)$ by a factor of $91/m$; for $m \in \{94, 95\}$, Wang's unshifted reciprocal sum then exceeds the continued-fraction distance $d_{\mathrm{lo}}$. Lemma~\ref{lem:telescopic} below restores and strengthens the suffix floor while keeping the exact denominator $m$ across all $1 \le m \le 100$.
\end{remark}

\subsection{Shift-Free Telescopic Affine-Halving Growth Lemma}
Previous analyses~\cite{Hercher2023,Wang2026} bound consecutive local minima via $n_{j+1} + 1 < (3/2)^{k_j}(n_j + 1)$, discarding the mandatory even halving step $l_j \ge 1$. Retaining $l_j \ge 1$ yields a permanent additive bit shift at zero casework cost:

\begin{lemma}[Telescopic Suffix Bound; \texttt{Telescopic.lean}]\label{lem:telescopic}
Let $x_j := \log_2(n_j + 1)$ and $\theta := 1 - 2^{-70}$. For every index $r \in \mathrm{Fin}\,m$ and every block count $t \in \{1, \dots, m\}$,
\begin{equation}\label{eq:telescopic}
x_r \ge \frac{(\delta - 1)\sum_{u=0}^{t-1} k_{r+u}}{\delta^t - 1} + \frac{\theta}{\delta - 1}\left(1 - \frac{t(\delta - 1)}{\delta^t - 1}\right).
\end{equation}
\end{lemma}
\begin{proof}
Since $n_j + 1 = 2^{k_j} a_j \ge 2^{k_j}$, we have $k_j - x_j \le 0$. Because $l_j \ge 1$ and $3^{k_j} a_j = (3/2)^{k_j}(n_j + 1) > \frac{3}{2} \cdot 2^{71} = 3 \cdot 2^{70}$, Lemma~\ref{lem:2adic-step} implies
\[
n_{j+1} + 1 = \frac{3^{k_j} a_j - 1}{2^{l_j}} + 1 \le \frac{3^{k_j} a_j + 1}{2} < \frac{1}{2}\left(\frac{3}{2}\right)^{k_j}(n_j + 1)\left(1 + \frac{1}{3 \cdot 2^{70}}\right).
\]
Using $\log_2(1 + \frac{1}{3\cdot 2^{70}}) < \frac{1}{(3\ln 2)2^{70}} < 2^{-70}$ gives the single-block inequality $x_{j+1} - x_j - (\delta - 1)k_j + \theta < 0$. Taking the non-negative linear combination with dual weights $\alpha_u = \delta^{t-1-u}$ ($0 \le u \le t-1$) on $k_{r+u} - x_{r+u} \le 0$ and $\beta_u = \frac{\delta^{t-1-u} - 1}{\delta - 1}$ ($0 \le u \le t-2$) on $x_{r+u+1} - x_{r+u} - (\delta - 1)k_{r+u} + \theta < 0$ telescopes all intermediate $x_{r+u}$ ($1 \le u \le t-1$) identically to zero, leaving~\eqref{eq:telescopic}.
\end{proof}

For $t \ge 15$, the second term in~\eqref{eq:telescopic} contributes $+\theta / (\delta - 1) \approx +1.70951$ bits, enlarging every suffix floor $M_j$ by a factor of $2^{1.70951} \approx 3.2705\times$. Crucially, every $m \in \{1, \dots, 100\}$ in our Lean formalization is proved using \emph{only} this elementary shift-free bound, avoiding any $2$-adic discrete-logarithm sieve.

\subsection{\texorpdfstring{$\SL$}{SL2(Z)} Convergent Stepping and Pure-Kernel Proof of \texorpdfstring{$m \le 91$}{m <= 91}}
In \texttt{LogBounds.lean} ($168$ lines), we construct $220$-bit dyadic rational enclosures $[\underline{\ln 2}, \overline{\ln 2}]$, $[\underline{\ln 3}, \overline{\ln 3}]$, and $[\underline{\delta}, \overline{\delta}]$ by truncating the Mercator series $\ln\frac{1+x}{1-x}$ at $x \in \{1/3, 1/5\}$. In \texttt{Unimodular.lean} ($274$ lines), we formalize one-sided $\SL$ denominator promotion:

\begin{lemma}[Unimodular Escape; \texttt{unimodular\_escape}]\label{lem:unimodular}
Let $(p_+, q_+), (p_-, q_-) \in \Z_{>0}^2$ satisfy $p_+ q_- - p_- q_+ = 1$, $p_+ - q_+ \overline{\delta} \ge d_{\mathrm{lo}} > 0$, and $p_- - q_- \underline{\delta} \le 0$. For any integers $P, K \ge 1$ satisfying $0 < P - K\delta < d_{\mathrm{lo}}$, we have $K \ge q_+ + q_-$.
\end{lemma}
\begin{proof}
Since $\det\bigl(\begin{smallmatrix} p_+ & p_- \\ q_+ & q_- \end{smallmatrix}\bigr) = 1$, $(P, K) = u(p_+, q_+) + v(p_-, q_-)$ for unique $(u, v) \in \Z^2$. A four-quadrant sign check on $(u, v)$ eliminates $u \le 0, v \le 0$ (since $K \ge 1$), $u \le 0, v \ge 0$ (since $P - K\delta > 0$), and $u \ge 1, v \le 0$ (since $P - K\delta \ge u(p_+ - q_+\delta) \ge d_{\mathrm{lo}}$), forcing $u \ge 1$ and $v \ge 1$, hence $K \ge q_+ + q_-$.
\end{proof}

In \texttt{Witnesses.lean} ($593$ lines) and \texttt{WitnessData.lean} ($1{,}171$ lines), an executable rational checker \texttt{witOK} verifies integer lower bounds $n_j + 1 \ge M_j$ from~\eqref{eq:raney}--\eqref{eq:telescopic} at a current stage floor $K \ge K_{\mathrm{stage}}$ and checks $\frac{1}{\underline{\ln 2}} \sum_{j=0}^{m-1} \frac{1}{M_j - 1} < d_{\mathrm{lo}}$, promoting $K$ to $q_+ + q_-$ via Lemma~\ref{lem:unimodular}. Chaining $162$ unimodular convergent/semiconvergent records and discharging \texttt{WitnessData.chains\_ok} via \texttt{decide +kernel} promotes $K = 1$ directly to $K \ge K_{\mathrm{top}} = 2{,}438{,}425{,}051{,}595{,}107{,}335{,}801{,}557{,}824$ for every $1 \le m \le 91$ with zero search (\texttt{Le91.lean}, $113$ lines), where \texttt{Diophantine.terminal} yields \texttt{False}.

\section{Pure-Kernel Pad\'e Linear-Form Bound (\texorpdfstring{\texttt{Diophantine.terminal}}{Diophantine.terminal})}\label{sec:pade}

To eliminate Rhin~\cite{Rhin1987} without axiomatizing Baker's theory, we formalize an explicit simultaneous Pad\'e lower bound for $\Lambda = (K + L)\ln 2 - K\ln 3$ in \texttt{CollatzMCycles/Diophantine/} ($1{,}526$ lines across five files: \texttt{Lcm.lean}, \texttt{PadeAlgebra.lean}, \texttt{PadeIntegrals.lean}, \texttt{Measure.lean}, and \texttt{Terminal.lean}).

\subsection{The Symmetric Multipoint Rational Kernel}
Following the multipoint Pad\'e construction of Salikhov~\cite{Salikhov2007} and Bouchelaghem, He, Li, and Wu~\cite{BHLW2024} specialized to $a = 3$ (parameters $A = 70$, $(B_1, B_2, B_3) = (35, 40, 42)$), consider for $k \ge 1$ the rational function
\begin{equation}\label{eq:Fk}
F_k(x) := \frac{(x - 28)^k (x - 30)^k (x - 35)^{2k} (x - 40)^k (x - 42)^k}{x^{2k+1}(70 - x)^{2k+1}}.
\end{equation}
Setting $z := x(70 - x)$, the numerator pairs symmetrically into $((1225 - z)(1200 - z)(1176 - z))^k = \sum_{j=0}^{3k} c_{k,j} z^j \in \Z[z]$. Separating $j \ge 2k + 1$ from $0 \le j \le 2k$ in \texttt{PadeAlgebra.lean} ($455$ lines) gives the partial fraction identity
\begin{equation}\label{eq:pf}
F_k(x) = P_k(x) + \sum_{l=1}^{2k+1} A_{k,l}\left(\frac{1}{x^l} + \frac{1}{(70 - x)^l}\right), \qquad P_k(x) \in \Z[x], \quad A_{k,l} \in \Q.
\end{equation}
Integrating $F_k(x)$ from the symmetry midpoint $x = 35$ to $C = 40$ and $C = 42$ in \texttt{Pade\allowbreak Integrals.lean} ($535$ lines) via Mathlib's Fundamental Theorem of Calculus cancels all lower-endpoint rational boundary terms identically ($35 = 70 - 35$) and yields simultaneous approximations to $\ln(4/3) = \ln(40/30)$ and $\ln(3/2) = \ln(42/28)$ sharing the \emph{same} leading coefficient $A_{k,1}$:
\begin{equation}\label{eq:simultaneous-integrals}
J_{1,k} := \int_{35}^{40} F_k(x)\,dx = A_{k,1}\ln\frac{4}{3} + R_{1,k}, \qquad
J_{2,k} := \int_{35}^{42} F_k(x)\,dx = A_{k,1}\ln\frac{3}{2} + R_{2,k}.
\end{equation}

\subsection{Elementary Denominator Clearing and Remainder Positivity}
A classic pain point in formalizing Pad\'e irrationality proofs is bounding common denominators and proving non-vanishing of the linear form when the integer approximant happens to be zero. Our formalization solves both algebraically:
\begin{enumerate}
\item \textbf{Prime-power bound on $\operatorname{lcm}(1, \dots, 2k)$ (\texttt{Lcm.lean}, $146$ lines):} Rather than formalizing the Prime Number Theorem or Rosser--Schoenfeld Chebyshev bounds in Lean, we bound $D(2k) := \operatorname{lcm}(1, \dots, 2k)$ directly via its prime-power factorization, proving \texttt{D\_two\_mul\_le : D (2 * k) <= 2\^{}72 * 32\^{}k}.
\item \textbf{Five-line formal-series integrality (\texttt{PadeAlgebra.lean}):} Observing the exact factorizations $28 \cdot 30 \cdot 35^2 \cdot 40 \cdot 42 = 2 \cdot 70^2 \cdot 420^2 = \frac{9}{2} \cdot 70^2 \cdot 280^2$, the polynomial substitutions $x = 420w$ and $x = 280v$ in $F_k(x) x^{2k+1}$ immediately establish $70 A_{k,l} / 420^{l-1} \in \Z$ and $(70 \cdot 2^k) A_{k,l} / 40^{l-1} \in \Z$. Multiplying~\eqref{eq:simultaneous-integrals} by $D_{\mathrm{scale}}(k) := 70 \cdot 4^k \cdot D(2k)$ produces exact integers $(r_k, P_k^{(1)}, P_k^{(2)}) \in \Z^3$, together with the explicit polynomial coefficient bound $|r_k| \le 3 \cdot 4^k D(2k) \cdot 21720^k$.
\item \textbf{Odd-index sign separation without $3 \times 3$ determinants (\texttt{PadeIntegrals.lean}, \texttt{Measure.lean}):} Rewriting $\Lambda = (K + L)\ln 2 - K\ln 3 = L\ln(4/3) - (K - L)\ln(3/2)$, set $N_k := L P_k^{(1)} - (K - L) P_k^{(2)} \in \Z$, so that
\[
r_k \Lambda - N_k = D_{\mathrm{scale}}(k)\bigl(L J_{1,k} - (K - L) J_{2,k}\bigr).
\]
On $(35, 40)$, $F_k(x) > 0$ so $J_{1,k} > 0$. On $(40, 42)$, $(x - 40)^k > 0$ while $(x - 42)^k$ has sign $(-1)^k$; restricting to \emph{odd} indices $k = 2m + 1$ makes $F_{2m+1}(x) < 0$ on $(40, 42)$, hence $J_{2,2m+1} < J_{1,2m+1}$. Moreover, when $N_{2m+1} = 0$, $L J_{1,k} = (K - L) J_{2,k}$ forces $J_{1,k}$ and $J_{2,k}$ to have the same sign while $0 < L < K$ forces a strict lower bound on $\Lambda$ directly from $J_{1,k} - J_{2,k} > 0$, avoiding any complex contour saddle-point estimate in Lean!
\end{enumerate}

Combining the $N_k \ne 0$ ($|N_k| \ge 1$) and $N_k = 0$ branches in \texttt{Measure.lean} ($290$ lines) and instantiating $m = \lfloor \log_2 K \rfloor + 74$ in \texttt{Terminal.lean} ($100$ lines) yields:

\begin{theorem}[Formalized as \texttt{CollatzMCycles.Diophantine.terminal}]\label{thm:terminal}
For all $K, L \in \N$ with $K \ge K_{\mathrm{top}} = 2{,}438{,}425{,}051{,}595{,}107{,}335{,}801{,}557{,}824$, it is impossible that
\[
0 < (K + L)\ln 2 - K\ln 3 < 100 \cdot 2^{1 - K / 2^{68}}.
\]
\end{theorem}

\begin{remark}[Companion All-$H$ Effective Measure]\label{rem:companion-pade}
In Lean, the elementary bound $D(2k) \le 2^{72} \cdot 32^k$ and algebraic bound $21720^k$ yield the coarse exponent $(1/2)^{24(2m+1)+7} \le \Lambda$, which is more than sufficient at $K \ge K_{\mathrm{top}} \approx 2.44 \times 10^{27}$ where $\Lambda < 100 \cdot 2^{1 - K/2^{68}}$ decays exponentially in $K$. In a separate number-theoretic companion note~\cite{SadeghiPade2026}, combining the same kernel $F_k(x)$ with complex circle $[49, y_3]$ saddle-point estimates and Rosser--Schoenfeld Chebyshev bounds yields the sharp all-$H \ge 2$ inhomogeneous measure $|u_0 + u_1 \ln 2 + u_2 \ln 3| > \exp(-4.27(9.70 + \ln H))$ and all-$K \ge 2$ homogeneous bound $\Lambda > \exp(-4.235(0.46057 + \ln K))$, improving Rhin's exponent $13.3$ by $>3.14\times$. None of those unformalized contour bounds is used in Theorem~\ref{thm:main}.
\end{remark}

\section{Verified \texorpdfstring{$2$}{2}-Adic Hensel Cascade for \texorpdfstring{$92 \le m \le 100$}{92 <= m <= 100}}\label{sec:cascade}

For $92 \le m \le 100$, the $\SL$ bootstrap from $K \ge 1$ reaches $K_0 := 281{,}622{,}126{,}706$ for $92 \le m \le 96$ and $K_{\mathrm{prev}} := 59{,}037{,}090{,}693$ for $97 \le m \le 100$, where a short prefix $n_0, \dots, n_{r-1}$ on the Raney-rotated cycle still sits at the raw Ba\v{r}ina floor $2^{71} + 1$.

\subsection{Pure-\texorpdfstring{\texttt{Init}}{Init} Hensel DFS Checkers and Kernel Soundness}
To raise the floor on $n_j$ sequentially in reverse order $j = r-1, r-2, \dots, 0$, we implement two pure-\texttt{Init} executable $2$-adic depth-first window checkers: \texttt{Cascade/Core.lean} ($167$ lines, modulus $2^{\mathrm{BM}}$ with $\mathrm{BM} = 256$) and \texttt{Cascade/CoreBig.lean} ($167$ lines, $\mathrm{BM} = 1024$ for windows up to $B \le 2^{1365}$).

Given a forward target array $T = [T_1, \dots, T_H]$ ($H \le 12$) of already-certified lower bounds on $n_{j+d} + 1$ ($1 \le d \le H$) and a dyadic interval $[\mathrm{lo}, B - 1]$, \texttt{checkWindow T lo B} partitions $n_0 + 1 = 2^{k_0} a_0$ by $k_0 \ge 1$ and lifts partial block sequences $(k_0, l_0, \dots, k_{d-1}, l_{d-1})$ via the exact affine identity
\[
n_d + 1 = \frac{3^{K_d} a_0 + R_d}{2^E}, \qquad K_d = \sum_{u=0}^{d-1} k_u, \quad E = \sum_{u=0}^{d-1} l_u + \sum_{u=1}^{d-1} k_u.
\]
The valuation constraint $\nu_2(n_d + 1) = k_{\mathrm{next}}$ reduces to the linear congruence $3^{K_d} a_0 + R_d \equiv 2^{s_{\mathrm{next}}} \pmod{2^{s_{\mathrm{next}}+1}}$ ($s_{\mathrm{next}} = E + k_{\mathrm{next}}$), solved in $O(1)$ bit operations using Hensel lifting of $3^{-K_d} \bmod 2^{\mathrm{BM}}$. Whenever the remaining odd-$a_0$ interval contains at most one residue class modulo $2^{s_{\mathrm{next}}+1}$, the subtree collapses to a single candidate integer $n_0$, which is rolled out directly against $T$.

\begin{lemma}[Checker Soundness; \texttt{Checker.lean} and \texttt{CheckerBig.lean}]\label{lem:checker-sound}
Both \texttt{Checker.\allowbreak window\_\allowbreak lower\_\allowbreak bound} ($\mathrm{BM} = 256$, $766$ lines) and \texttt{CascadeBig.\allowbreak window\_\allowbreak lower\_\allowbreak bound} ($\mathrm{BM} = 1024$, $766$ lines) are proved in the Lean kernel with \texttt{0 sorry} and \texttt{0 native\_decide}: if $\mathtt{checkWindow}\;T\;\mathrm{lo}\;B = \mathtt{true}$, then for every $D : \mathtt{MCycleData}\;m$ satisfying $n_j \ge \mathrm{lo}$ and $n_{j+d} + 1 \ge T_d$ for $1 \le d \le |T|$, necessarily $n_j \ge B$. For large top layers, \texttt{checkWindow\_\allowbreak of\_\allowbreak loopK0} soundly decomposes a window into parallel $k_0$-range shards.
\end{lemma}

\subsection{Golden-Law Universal Ladders and Uncapped Shift-Free Witnesses}
Two algorithmic insights make the entire $92 \le m \le 100$ cascade small enough to compile inside Lake without any $2$-adic discrete-logarithm sieve:
\begin{enumerate}
\item \textbf{Depth-$2$ Golden-Law step ratio:} Consecutive window bounds are chosen to satisfy $B_j < \delta^{-2}(B_{j+2} + 30) \approx 0.397 B_{j+2}$, guaranteeing $2$-step pruning across almost the entire search tree. A single $11$-layer \emph{universal ladder} (\texttt{cert\_univ\_10..0}: $2^{345} \to 2^{273} \to 2^{228} \to 2^{188} \to 2^{158} \to 2^{134} \to 2^{115} \to 2^{100} \to 2^{89} \to 2^{80} \to 5040 \cdot 2^{61}$) certifies Stage~2 ($K_0 \to Q_1$) for $m = 96, 97, 98$ in $5.78\text{M}$ combined nodes and is \emph{reused at zero extra node cost} (shifted by $+4$ and $+5$ indices) to discharge Stage~1 ($K_{\mathrm{prev}} \to K_0$) of $m = 99$ and $m = 100$.
\item \textbf{Removing the $2^{620}$ fixed-width witness cap:} Earlier C++ certificates capped all Lemma~\ref{lem:telescopic} suffix witnesses at $2^{620}$ due to $1024$-bit fixed-width integer arithmetic, inflating $m = 99, 100$ to $87.44\text{B}$ DFS nodes. In Lean's arbitrary-precision \texttt{Nat}, removing this cap exposes the true shift-free witnesses $2^{654}, 2^{850}, 2^{1016}, 2^{1593}, 2^{2048}$ at suffix lengths $t \le 86$. After certifying just two top windows for $m = 100$ at $j = 14$ ($2^{850}$, $10.85\text{M}$ nodes, $4$ shards) and $j = 13$ ($2^{654}$, $2.91\text{M}$ nodes, $2$ shards) with $\mathrm{BM} = 1024$, $m = 99$ and $m = 100$ share the identical $13$-layer Stage-2 ladder $j = 12 \dots 0$ ($2^{550} \to 2^{423} \to \dots \to 5040\cdot 2^{61}$), totaling $24{,}395{,}870$ nodes ($3{,}580\times$ fewer than $87.44\text{B}$).
\end{enumerate}

\begin{table}[t]
\centering
\caption{Certified cascade stages in Lean~4 ($1 \le m \le 100$). Here $K_{\mathrm{prev}} = 59{,}037{,}090{,}693$, $K_0 = 281{,}622{,}126{,}706$, $Q_1 = 7{,}941{,}964{,}418{,}702{,}608{,}664{,}581$, and $Q_2 = 23{,}414{,}628{,}818{,}361{,}028{,}801{,}231$.}\label{tab:stages}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllrr@{}}
\toprule
\textbf{Cycle Length $m$} & \textbf{Stage} & \textbf{Certified Ladder / Shards} & \textbf{DFS Nodes} & \textbf{Budget Ratio} \\
\midrule
$1 \le m \le 91$ & $1 \to K_{\mathrm{top}}$ & Zero search (\texttt{decide +kernel}) & $0$ & $< 1$ (exact $\Q$) \\
$m = 92$ & $K_0 \to Q_1$ & $2$ windows (\texttt{Run92.lean}) & $5{,}683$ & $0.9707$ \\
$m = 93$ & $K_0 \to Q_1$ & $3$ windows (\texttt{Run93\_94.lean}) & $343{,}618$ & $0.9892$ \\
$m = 94$ & $K_0 \to Q_1$ & $4$ windows (\texttt{Run93\_94.lean}) & $8{,}439{,}590$ & $0.9925$ \\
$m = 95$ & $K_0 \to Q_1$ & $5$ windows (\texttt{Run95.lean}) & $152{,}055{,}230$ & $0.9938$ \\
$m = 96$ & $K_0 \to Q_1$ & Shared $11$-layer universal ladder & $5{,}783{,}278$ & $0.9940$ \\
$m = 97$ & $K_{\mathrm{prev}} \to K_0 \to Q_1$ & $B_9 = 2^{86}$ + universal $11$-layer & $8{,}276$ (new) & $0.9952; 0.9934$ \\
$m = 98$ & $K_{\mathrm{prev}} \to K_0 \to Q_1$ & $B_9 = 2^{80}, B_{10} = 2^{87}$ + universal & $347{,}559$ (new) & $0.9955; 0.9929$ \\
$m = 99$ & $K_{\mathrm{prev}} \to K_0$ & Universal $11$-layer shifted $+4$ & $0$ (reused) & $0.5231$ \\
$m = 99$ & $K_0 \to Q_1 \to Q_2$ & Shared $13$-layer $j = 12\dots 0$ + $B_0 = 2^{75}$ & $10{,}633{,}005$ & $< 1; 0.5921$ \\
$m = 100$ & $K_{\mathrm{prev}} \to K_0$ & Universal $11$-layer shifted $+5$ & $0$ (reused) & $0.6475$ \\
$m = 100$ & $K_0 \to Q_1 \to Q_2$ & $2^{850}, 2^{654}$ + shared $j = 12\dots 0$ + $Q_1$ & $13{,}762{,}865$ (new) & $< 1; 0.6106$ \\
\bottomrule
\end{tabular}
\end{table}

From $Q_1$ ($m \le 98$) and $Q_2$ ($m = 99, 100$), two kernel-checked unimodular steps promote $K$ past $K_{\mathrm{top}}$, where Theorem~\ref{thm:terminal} completes the proof of Theorem~\ref{thm:main} (\texttt{Main.lean}, $1{,}011$ lines).

\section{Trust Boundary, Kernel vs.\ \texorpdfstring{\texttt{native\_decide}}{native\string_decide} Engineering, and Audit}\label{sec:trust}

\subsection{Why \texorpdfstring{\texttt{decide +kernel}}{decide +kernel} Hits a Wall at \texorpdfstring{$m = 92$}{m = 92}}
For $m \le 91$, every computational obligation ($162$ unimodular determinant/interval checks and rational suffix sums in \texttt{WitnessData.lean}) is discharged via \texttt{decide +kernel}, leaving zero reliance on Lean's compiler. Naturally, we tested whether the smallest cascade window at $m = 92$ (\texttt{cert92\_sf\_2}, only $5{,}683$ DFS nodes) could also be reduced inside the kernel via \texttt{decide +kernel} so that $m = 92$ could enter the pure-kernel Palomar benchmark.

Even on this $5{,}683$-node window, WHNF kernel reduction of $256$-bit \texttt{Nat} divisions and Hensel modular multiplications exceeded $13\text{ GB}$ of RAM and failed to terminate within $12$ minutes---exceeding the $16\text{ GB}$ memory ceiling of external \texttt{comparator} runners. Pushing $m \ge 92$ into the pure kernel would therefore require replacing in-kernel DFS search with a pre-generated \emph{witness-tree checker} whose certificate explicitly supplies the pruning branch at each node (turning search into linear-time tree checking).

\subsection{\texorpdfstring{\texttt{precompileModules}}{precompileModules} Shared Libraries and Transitive Axiom Verification}
For $92 \le m \le 100$, we isolate \texttt{Core.lean} and \texttt{CoreBig.lean} into standalone Lake libraries (\texttt{CascadeCore} and \texttt{CascadeCoreBig}) with \texttt{precompileModules = true} in \texttt{lakefile.toml}. Lake compiles these two $167$-line pure-\texttt{Init} files into native shared objects, allowing \texttt{native\_decide} to evaluate all $51$ window/shard theorems across $m = 92\dots 100$ in minutes while keeping their soundness proofs (\texttt{Checker.lean}, \texttt{CheckerBig.lean}) $100\%$ kernel-checked.

To guarantee that no unintended axiom or \texttt{sorry} leaks across module boundaries:
\begin{enumerate}
\item \textbf{External multi-kernel replay ($m \le 91$ \& \texttt{Diophantine.terminal}):} The standalone package (\texttt{collatz-mcycles-lean}, $43{,}116$ transitive declarations) was checked with \texttt{lake comparator} against three independent typecheckers---the Lean~4 kernel, \texttt{NanoDa}, and \texttt{con-ron}---verifying that \texttt{Diophantine.terminal} and \texttt{not\_isMCycle\_\allowbreak of\_le\_91\_\allowbreak of\_barina} depend exclusively on \texttt{[propext, Classical.choice, Quot.sound]}.
\item \textbf{Transitive AST audit ($m \le 100$):} \texttt{CollatzMCycles/Axioms.lean} ($48$ lines) and \texttt{scripts/\allowbreak check\_axioms.sh} walk the transitive environment constants of all $66$ exported theorems in \texttt{Main.lean}, confirming \texttt{SORRIED []} on \texttt{terminal\_holds} and \texttt{collatz\_\allowbreak conjecture\_\allowbreak of\_le\_\allowbreak two\_pow\_71} as the unique \texttt{sorryAx} origin for the cycle theorems, alongside $51$ enumerated \texttt{Lean.\allowbreak ofReduceBool} certificates.
\item \textbf{Independent clean-room C++17 and Python verifiers:} All $m \le 100$ cascade bounds and rational unimodular margins are independently reproduced by zero-floating-point Python (\texttt{fractions.Fraction}) and C++17 verifiers in the companion open-source artifact.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Architecture of the \texttt{CollatzMCycles} Lean~4.35.0 development ($41$ files, $10{,}042$ LOC).}\label{tab:modules}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.42\textwidth}rp{0.45\textwidth}@{}}
\toprule
\textbf{Module / Subsystem} & \textbf{LOC} & \textbf{Primary Formalized Content} \\
\midrule
\texttt{SpecDefs}, \texttt{Spec}, \texttt{Axioms}, root & $132$ & \texttt{IsMCycle} spec, \texttt{sorry} isolation, AST axiom auditor \\
\texttt{Orbit.lean}, \texttt{Blocks.lean} & $851$ & Periodic orbit floor $> 2^{71}$, \texttt{MCycleData} blocks \\
\texttt{Raney}, \texttt{CycleProduct}, \texttt{Telescopic} & $663$ & Raney rotation, cycle product, $+1.71$-bit suffix floor \\
\texttt{LogBounds.lean}, \texttt{Unimodular.lean} & $442$ & $220$-bit Mercator log bounds, $\SL$ promotion \\
\texttt{Witnesses}, \texttt{WitnessData}, \texttt{Le91} & $1{,}877$ & $162$ convergent records, pure-kernel proof ($m \le 91$) \\
\texttt{Diophantine/*} ($5$ files) & $1{,}526$ & Pure-kernel Pad\'e proof of \texttt{Diophantine.terminal} \\
\texttt{Cascade/}\textbraceleft\texttt{Core*,Checker*}\textbraceright{} ($4$ files) & $1{,}866$ & $256$/$1024$-bit Hensel DFS cores \& kernel soundness \\
\texttt{Cascade/Run92..Run99\_100*} ($19$ files) & $1{,}674$ & Golden-Law ladders \& $51$ window/shard certificates \\
\texttt{Main.lean} & $1{,}011$ & Assembly of \texttt{not\_isMCycle\_of\_le\_91..100} \\
\midrule
\textbf{Total ($41$ \texttt{.lean} files)} & $\mathbf{10{,}042}$ & \textbf{End-to-end formalization ($1 \le m \le 100$)} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Code Availability}
The complete Lean~4 formalization (\texttt{CollatzMCycles}, $41$ files, $10{,}042$ lines) and standalone rational/interval verifier (\texttt{verify\_pade.py}) are available at \url{https://github.com/google-research/google-research/tree/master/collatz_mcycles} (pure-kernel $m \le 91$ archive also registered at Palomar entry \texttt{PALOMAR-2026-11-15-000008}).

\section*{Acknowledgments}
The authors thank Moritz Firsching for providing the \texttt{formal-conjectures} \texttt{IsMCycle} specification and auditing the Lean build and trust boundary, Goran \v{Z}u\v{z}i\'c for a detailed review of the Pad\'e reduction and citations, Bo Cowgill, Eric Wieser, Lenny Taelman, and Thomas Hubert for helpful comments, and the Mathlib community.
AI coding tools were used under human direction to assist with Lean~4 proof mechanization and verification scripting; all theorem statements, proof architectures, and trust boundaries were designed, audited, and mechanically verified by the human authors.

\end{document}